\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Beyond the Square Root in Borsuk's Problem},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\vecop}{\operatorname{vec}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\T}{\mathcal T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Beyond the Square Root in Borsuk's Problem}
\author{Samuel Korsky}
\date{December 21, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent For some absolute $c>0$ and all sufficiently large $n$, we construct a compact set in $\R^n$ requiring at least $\exp(n^{1/2+c})$ parts of strictly smaller diameter.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $b(n)$ be the least integer such that every bounded set of positive diameter in $\R^n$ can be partitioned into at most $b(n)$ sets of strictly smaller diameter. The vertices of a regular simplex show that $b(n)\ge n+1$, since each part can contain at most one vertex. In 1933, Borsuk~\cite{borsuk} asked whether equality always holds.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that for all sufficiently large $n$,
\[
\log b(n)\ge n^{1/2+c}.
\]
The lower bound holds for compact subsets of the unit sphere in $\R^n$.
\end{theorem}

In 1993, Kahn and Kalai~\cite{kahnkalai} disproved Borsuk's conjecture by showing that $b(n)\ge 1.2^{\sqrt n}$ for all sufficiently large $n$. Their construction combines a theorem of Frankl and Wilson~\cite{franklwilson} on forbidden intersections with a quadratic map. Raigorodskii~\cite{raigorodskii} used vectors with coordinates in $\{-1,0,1\}$ to improve the base to $1.2255\ldots$. More recently, Akhiiarov, Koshelev, Kupavskii and Raigorodskii~\cite{formal} obtained a base of $1.37$ for all sufficiently large dimensions, up to an $o(1)$ term, and $1.3839$ along a subsequence, using polynomials over formal power series.

It is worth recalling why the square root occurs. For unit vectors $x,y\in\R^d$, the orthogonal projections onto the lines they span satisfy
\[
\norm{xx^{\mathsf T}-yy^{\mathsf T}}_{\mathrm F}^2=2\bigl(1-(x\cdot y)^2\bigr),
\]
where $\norm{\cdot}_{\mathrm F}$ denotes the Frobenius norm. Thus orthogonal vectors give pairs at the largest possible distance. The projections are symmetric matrices of trace one, so they lie in an affine space of dimension $d(d+1)/2-1$.

For example, take $d=4p$ for a prime $p$. For each $2p$-element subset $A$ of $\{1,\ldots,4p\}$ containing $1$, take the unit vector with coordinates $1/\sqrt d$ on $A$ and $-1/\sqrt d$ elsewhere. Two such vectors are orthogonal exactly when $|A\cap B|=p$. Suppose that a family of these sets avoids this intersection size. Over $\F_p$, the polynomial
\[
1-\left(\sum_{i\in A}x_i\right)^{p-1}
\]
takes the value one at the indicator of $A$ and zero at the indicator of every other member of the family. These polynomials are therefore linearly independent as functions on the family. Since $x_i^2=x_i$ on indicator vectors, the family has size at most $\sum_{j<p}\binom{4p}{j}$. To see the size of the saving, the binomial theorem gives
\[
\sum_{j<p}\binom{4p}{j}\le 3^p(1+1/3)^{4p}=(256/27)^p,\qquad \binom{4p-1}{2p-1}\ge\frac{16^p}{2(4p+1)}.
\]
Thus a part of smaller diameter contains an exponentially small fraction of the projections. In this form of the Kahn--Kalai construction, the logarithm of the number of parts grows linearly in $d$, while the dimension grows quadratically.

The preceding examples are finite. For compact sets one can also use the full family of real projections. The double-cap bound of Ibiapina, Gomes, Pio, Belo and Ferreira~\cite{doublecap} gives a lower bound of $2^{(1/\sqrt 2-o(1))\sqrt n}$ by this construction. Indeed, the inverse image of the closure of each part contains no orthogonal pair, so its spherical measure is at most that of two opposite caps of angular radius $\pi/4$. This measure is $2^{-d/2+o(d)}$, as one sees by integrating $\sin^{d-2}\theta$ over $[0,\pi/4]$ and comparing with the integral over $[0,\pi/2]$. Using projections onto quaternionic lines, the author~\cite{quaternionic} obtained $2^{(\sqrt 2-o(1))\sqrt n}$.

Theorem~\ref{thm:main} implies that $b(n)^{1/\sqrt n}$ tends to infinity. There is still a large gap to the upper bounds. Schramm~\cite{schramm} and Bourgain and Lindenstrauss~\cite{bourgain} proved that $b(n)\le(\sqrt{3/2}+o(1))^n$. A recent improvement~\cite{upper} replaces $\sqrt{3/2}$ by $\sqrt{9536/6375}=1.22304\ldots$. Kalai~\cite[Problems 2.1 and 2.2]{kalai} asks whether $b(n)$ grows exponentially in $n$ and whether restricting to finite sets changes $b(n)$. Our argument leaves both questions open. The distinction matters even for a circle. An open semicircle contains no antipodal pair, yet its diameter equals that of the circle.

Our starting point is the identity $\ip{xx^{\mathsf T}}{yy^{\mathsf T}}=(x\cdot y)^2$. What happens if we replace the square of one bilinear form by a sum of squares? For $k\times\ell$ matrices $X,Y$ we consider
\[
\sum_j\ip{A_j}{XY^{\mathsf T}}^2,
\]
where $\ip{\cdot}{\cdot}$ is the Frobenius inner product. For the single matrix $A_1=I_k$ this is just the square of the ordinary inner product on $\R^{k\ell}$. In general, a pair gives zero precisely when $XY^{\mathsf T}$ is orthogonal to the span of the $A_j$.

The key is that two different quantities now enter the problem. When $\sum_j A_j\otimes A_j$ is positive semidefinite of rank $D$, we can realise the displayed sum as an inner product in dimension $D\ell^2$. The number of parts depends on how the singular values are distributed in the span of the $A_j$.

Suppose this span contains $I_k$ and the first $r$ singular values of any matrix in it account for at most half its squared Frobenius norm. Section~\ref{sec:geometry} shows that for $\ell=k^4$ the logarithm of the number of parts is at least a constant times $r\ell$. We therefore want $r/\sqrt D$ to be large.

For $A_1=I_k$ we have $D=k^2$ and $r=\lfloor k/2\rfloor$. Section~\ref{sec:construction} gives a family for which $r/\sqrt D$ grows as a positive power of the dimension. Repeated translations reduce the rank. The signs of these translations do not affect the rank, so we can choose them to control the singular values. Sections~\ref{sec:remainder} and~\ref{sec:concentration} reduce this to a single estimate on the signs. We prove the estimate in Sections~\ref{sec:signs} and~\ref{sec:products}, using a counting lemma about permutations whose proof occupies the last two sections.

\section{A quadratic map on matrices}
\label{sec:geometry}

Recall that $\ip{X}{Y}=\tr(X^{\mathsf T}Y)$ for real matrices. Write $s_1(X)\ge s_2(X)\ge\cdots$ for the singular values of $X$, so that $\sum_j s_j(X)^2=\norm{X}_{\mathrm F}^2$.

\begin{lemma}\label{lem:geometry}
Let $A_1,\ldots,A_m$ be real $k\times k$ matrices whose linear span $E$ contains the identity. Suppose that the matrix
\[
M=\sum_{j=1}^m A_j\otimes A_j
\]
is positive semidefinite of rank $D$. Suppose also that for some positive integer $r$,
\begin{equation}\label{eq:spread}
\sum_{j=1}^r s_j(T)^2\le \frac12\norm{T}_{\mathrm F}^2\qquad(T\in E).
\end{equation}
If $k$ is sufficiently large and $\ell=k^4$, there is a compact subset of the unit sphere in $\R^{D\ell^2}$ requiring $\exp(\Omega(r\ell))$ parts of smaller diameter.
\end{lemma}

\begin{proof}
Write $X_1,\ldots,X_\ell$ for the columns of a $k\times\ell$ matrix $X$. Associate to $X$ the vector whose $(a,b)$ block is $M^{1/2}(X_a\otimes X_b)$ for $1\le a,b\le\ell$. Each block belongs to a fixed space of dimension $D$. The inner product of the vectors associated to $X$ and $Y$ is
\[
\sum_{j=1}^m\sum_{a,b=1}^{\ell}(X_a^{\mathsf T}A_jY_a)(X_b^{\mathsf T}A_jY_b)=\sum_{j=1}^m\ip{A_j}{XY^{\mathsf T}}^2.
\]
For $Y=X\ne0$ this is positive, since $I\in E$ and $\ip{I}{XX^{\mathsf T}}>0$. We can therefore normalise the vector to have length one. The resulting distance is at most $\sqrt2$, with equality precisely when $P(XY^{\mathsf T})=0$, where $P$ denotes orthogonal projection onto $E$.

Let $X,Y$ be independent $k\times\ell$ matrices with independent standard normal entries. We use the compact set
\[
K=\left\{X:\left\|XX^{\mathsf T}/\ell-I\right\|_{\mathrm F}\le\tfrac12\right\}.
\]
The variances of the diagonal and off-diagonal entries of $XX^{\mathsf T}/\ell$ are $2/\ell$ and $1/\ell$, respectively. Hence $\E\left[\norm{XX^{\mathsf T}/\ell-I}_{\mathrm F}^2\right]=k(k+1)/\ell$ and $\Prob(X\in K)\ge1/2$ for large $k$.

Fix a compact $A\subseteq K$ containing no pair with $P(XY^{\mathsf T})=0$. We will show that $\Prob(X\in A)\le\exp(-\Omega(r\ell))$. Write $Z=P(XY^{\mathsf T})$ and
\[
\phi(T)=\E\left[\ind_A(X)\ind_A(Y)e^{\mathrm i\ip{T}{Z}}\right]\qquad(T\in E).
\]
We first bound $\phi$ uniformly in $A$. Apply Cauchy--Schwarz in $Y$ to remove $\ind_A(Y)$, and expand the square using an independent copy $X'$ of $X$. A second application in $(X,X')$ removes both remaining indicators. This gives
\[
|\phi(T)|^4\le\E_{X,X'}\left[\left|\E_Y\left[e^{\mathrm i\ip{T^{\mathsf T}(X-X')}{Y}}\right]\right|^2\right]=\det(I+4TT^{\mathsf T})^{-\ell/2}.
\]
Indeed, for a standard normal $g$, integration by parts gives $\psi'(t)=-t\psi(t)$ for $\psi(t)=\E\left[e^{\mathrm i tg}\right]$, so $\psi(t)=e^{-t^2/2}$. The inner expectation squared in modulus is therefore $\exp(-\norm{T^{\mathsf T}(X-X')}_{\mathrm F}^2)$. Diagonalising $TT^{\mathsf T}$ and integrating one column at a time gives the determinant.

Put $a=\norm{T}_{\mathrm F}^2/r$. If $4s_{r+1}(T)^2\ge a$, the first $r$ factors of the determinant already give $(1+a)^r$. Otherwise $4s_j(T)^2\le a$ for $j>r$, and their sum is at least $2ra$ by \eqref{eq:spread}. Concavity of $\log(1+x)$ on $[0,a]$ gives the same bound using the remaining factors. Thus
\begin{equation}\label{eq:decay}
|\phi(\sqrt r\,U)|\le(1+\norm{U}_{\mathrm F}^2)^{-r\ell/8}.
\end{equation}

We now use the fact that $Z$ stays away from zero on $A\times A$. For $z>0$ and $h=\dim E$, the same one-dimensional Gaussian integral gives
\[
I(z)=\int_E\phi(\sqrt r\,U)e^{-z\norm{U}_{\mathrm F}^2}\,dU=\left(\frac{\pi}{z}\right)^{h/2}\E\left[\ind_A(X)\ind_A(Y)e^{-r\norm{Z}_{\mathrm F}^2/(4z)}\right].
\]
The right-hand side tends to zero faster than every power of $z$ as $z\downarrow0$. On the left we can approximate the exponential by a polynomial of high degree. Every coefficient of the resulting polynomial must therefore vanish.

In detail, put $j=\lfloor r\ell/16\rfloor$ and expand $e^{-zx}$ through degree $j-1$ in $z$, where $x=\norm{U}_{\mathrm F}^2$. By \eqref{eq:decay} the integrated remainder is at most
\[
\frac{z^j}{j!}\int_E x^j(1+x)^{-r\ell/8}\,dU\le\frac{z^j}{j!}\pi^h.
\]
For the inequality, in orthonormal coordinates $u_1,\ldots,u_h$ on $E$ we have $(1+x)^{r\ell/16}\ge\prod_i(1+u_i^2)$ since $h\le k^2\le r\ell/16$. Each integral of $(1+u_i^2)^{-1}$ is $\pi$. The polynomial of degree less than $j$ is $O(z^j)$ at zero, so it vanishes identically. The remainder bound now holds for $|I(z)|$ at every $z>0$.

Take $z=r\ell/512$. Since $j!\ge(j/e)^j$, we have $z^j/j!\le4^{-j}$ for large $k$. As $h\log(r\ell)=o(r\ell)$, it follows that
\[
\E\left[\ind_A(X)\ind_A(Y)e^{-128\norm{Z}_{\mathrm F}^2/\ell}\right]\le e^{-\Omega(r\ell)}.
\]
For fixed $X\in K$ and unrestricted $Y$, the Gaussian vector $Z$ has covariance at most $2\ell I$, since $\norm{T^{\mathsf T}X}_{\mathrm F}^2\le2\ell\norm{T}_{\mathrm F}^2$. Consequently
\[
\E\left[\ind_A(X)\ind_A(Y)e^{\norm{Z}_{\mathrm F}^2/(8\ell)}\right]\le 2^{h/2}.
\]
Taking the geometric mean of the two bounds with weights $1/1025$ and $1024/1025$, H\"older's inequality gives $\Prob(X\in A)^2\le e^{-\Omega(r\ell)}$.

Since $K$ has probability at least $1/2$, it contains a pair giving distance $\sqrt2$. For each part of smaller diameter in a partition of its image, take the inverse image in $K$ of the closure of that part. These compact sets cover $K$ and each satisfies the bound just proved. This also handles partitions into nonmeasurable sets.
\end{proof}

\section{The construction}
\label{sec:construction}

By Lemma~\ref{lem:geometry}, the ratio of our lower bound for the logarithm to the square root of the dimension is at least a constant times $r/\sqrt D$. We first arrange for $D$ to be small. We then have some freedom to choose signs without changing $D$.

Let $q=2^h-1$, let $t\ge q^{20}$ be an integer and put
\[
G=(\F_2^h)^t,\qquad \alpha=t/q.
\]
We call the $t$ coordinates of $G$ sites. The support of a word $v\in G$ is the set of sites where it is nonzero, and $|v|$ is the size of its support. There are $q$ nonzero symbols at each site. For each word $i$ with $|i|=t$, let $W_i$ be the subgroup consisting of the words obtained by replacing any subset of the symbols of $i$ by zero. There are $N=q^t$ such subgroups, each of size $s=2^t$.

Given a bilinear form $F:G\times G\to\F_2$, define orthogonal matrices indexed by $G$ by setting
\[
U_v e_w=(-1)^{F(v,w)}e_{v+w}.
\]
Since $U_vU_w=(-1)^{F(v,w)}U_{v+w}$, the conjugations $C_v(X)=U_v XU_v^{\mathsf T}$ satisfy $C_vC_w=C_{v+w}$. Define
\[
L_i(X)=\sum_{v\in W_i}C_v(X),\qquad \mathcal L(X)=\bigoplus_{|i|=t}L_i(X).
\]
Thus the range of $\mathcal L$ consists of block diagonal matrices of size $k=N|G|=[q(q+1)]^t$.

\begin{lemma}\label{lem:range}
For all sufficiently large $q$ and every $t\ge q^{20}$, one can choose $F$ so that \eqref{eq:spread} holds on the range of $\mathcal L$ with $r=\lfloor Ns e^{-\alpha/8}\rfloor$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:range}]
Take the images $A_{ab}=\mathcal L(E_{ab})$ of the matrix units, where $a,b\in G$. Their span contains the identity since $\mathcal L(I)=sI$. To compute the rank in Lemma~\ref{lem:geometry}, identify a matrix $X$ with the vector $\vecop(X)=\sum_{a,b}X_{ab}\,e_a\otimes e_b$. Then
\[
\sum_{a,b} E_{ab}\otimes E_{ab}=\vecop(I)\vecop(I)^{\mathsf T}.
\]
It follows that $\sum_{a,b} A_{ab}\otimes A_{ab}$ is block diagonal, with block $(i,j)$ equal to
\[
\sum_{v\in W_i,\,w\in W_j}\vecop(U_vU_w^{\mathsf T})\vecop(U_vU_w^{\mathsf T})^{\mathsf T}.
\]
This is positive semidefinite of rank $|W_i+W_j|$. Indeed, $U_vU_w^{\mathsf T}=\pm U_{v+w}$, and distinct translations have disjoint matrix supports.

At a site where $i$ and $j$ agree, the sum of the two subgroups has two possible symbols. At a site where they differ it has four. Summing over the $q$ equal and $q(q-1)$ unequal ordered pairs at each site gives
\[
D=\sum_{i,j}|W_i+W_j|=(4q^2-2q)^t=(Ns)^2\left(1-\frac1{2q}\right)^t.
\]
In particular, $\sqrt D\le Ns e^{-\alpha/4}$, so $r/\sqrt D\ge\tfrac12 e^{\alpha/8}$.

Fix one sufficiently large $q$. With $\ell=k^4$, the dimensions $n_t=D\ell^2$ form a geometric progression of ratio $H=(4q^2-2q)[q(q+1)]^8$. For $n_t\le n<n_{t+1}$, embed the example in $\R^n$ by adjoining zero coordinates. Lemma~\ref{lem:geometry} gives
\[
\log b(n)\gg r\ell\gg\sqrt{n_t}\,e^{t/(8q)}\gg n^{1/2+1/(8q\log H)}.
\]
Taking any smaller positive exponent in place of $1/(8q\log H)$ absorbs the implicit constant.
\end{proof}

It remains to choose the signs. Without signs, the constant unit vector $x$ would satisfy $\ip{x}{U_v x}=1$ for every $v$, and the sum in \eqref{eq:sign} below would equal $(1+R)^t$ for $y=x$. We will make the sum small simultaneously for all pairs of unit vectors.

\begin{lemma}\label{lem:sign}
One can choose $F$ so that for every fixed $R\ge1$ and all complex unit vectors $x,y$,
\begin{equation}\label{eq:sign}
\sum_{v\in G}(R/q)^{|v|}|\ip{x}{U_v y}|^2\le e^{o(\alpha)}.
\end{equation}
\end{lemma}

Here and throughout the proof, the asymptotics are as $q\to\infty$, uniformly for $t\ge q^{20}$. Constants may depend on fixed parameters such as $R$. This uniformity is what allowed us to fix $q$ and then let $t$ tend to infinity. All logarithms are natural unless a base is indicated.

We first deduce Lemma~\ref{lem:range} from Lemma~\ref{lem:sign}. The proof of Lemma~\ref{lem:sign} starts in Section~\ref{sec:signs} and can be read independently.

\section{A fourth moment estimate}
\label{sec:remainder}

Assume \eqref{eq:sign}. For a matrix $T$ let $\norm{T}_{(r)}^2=\sum_{j=1}^r s_j(T)^2$. By the singular value decomposition, $\norm{T}_{(r)}$ is the largest Frobenius norm of $PT$ over orthogonal projections $P$ of rank $r$. In particular it satisfies the triangle inequality. We will prove the stronger conclusion
\begin{equation}\label{eq:small}
\norm{\mathcal L(X)}_{(r)}=o(1)\norm{\mathcal L(X)}_{\mathrm F}.
\end{equation}
It suffices to consider Hermitian $X$. Indeed, writing $X=Y+\mathrm i Z$ with $Y,Z$ Hermitian, the squared Frobenius norms of $\mathcal L(Y)$ and $\mathcal L(Z)$ add to that of $\mathcal L(X)$. We use $X^*$ for the conjugate transpose and $\ip{X}{Y}=\tr(X^*Y)$. For Hermitian $X$, taking absolute values or signs of its eigenvalues in an orthonormal eigenbasis gives $|X|$ or $\sgn(X)$, respectively.

Let $i$ be uniform among words of weight $t$. Write $\tau(T)=\tr(T)/s$ for matrices of any size, with the same divisor $s=|W_i|$ throughout. For each site $j$ define the average
\[
R_j=\frac1q\sum_{\supp v=\{j\}}C_v.
\]
The $C_v$ are commuting self-adjoint involutions. Also $L_i^*L_i=sL_i$, and $v\in W_i$ with probability $q^{-|v|}$. Hence
\[
\frac{\norm{\mathcal L(X)}_{\mathrm F}^2}{Ns}=\E_i\left[\tau(L_i(X)^2)\right]=\ip{X}{\D X},\qquad \D=\prod_{j=1}^t(I+R_j).
\]
Averaging two successive translations at the same site gives $R_j^2=q^{-1}I+(1-q^{-1})R_j$. Its eigenvalues are therefore in $\{1,-1/q\}$, so $\D\succeq(1-1/q)^t I$. We write $\norm{X}_{\D}^2=\ip{X}{\D X}$ and normalise $\norm{X}_{\D}=1$. In particular $\norm{X}_{\mathrm F}\le e^{O(\alpha)}$.

Our first aim is to write $X=Y+Z$ so that the fourth moment of $L_i(Z)$ is small and $Y$ is a sum of translates of matrices supported on a common subspace of dimension $e^{O(\alpha)}$. We will obtain $Y$ by subtracting one matrix at a time. The next estimate tells us that if the fourth moment is large, some weighted sum of translates of $Z$ has an eigenvalue of large absolute value. An associated eigenvector will give the next matrix to subtract.

For $J\subseteq\{1,\ldots,t\}$ let $K_J=\prod_{j\in J}(I+7R_j)$. The factor $7$ will come from the seven nonempty choices at a site in a fourth power. We record two bounds that hold for every product $K$ of a bounded number of maps $K_J$, $\D$ and $\D^{-1}$. For some constant $C$,
\begin{equation}\label{eq:coeff}
K=\sum_{v\in G} c_v C_v,\qquad |c_v|\le e^{C\alpha}(C/q)^{|v|},\qquad |\ip{uu^*}{K(ww^*)}|\le e^{C\alpha}
\end{equation}
for unit vectors $u,w$. Moreover, $c_v$ depends only on $\supp v$. Indeed, the quadratic relation for $R_j$ gives
\[
(I+R_j)^{-1}=\left(1+\frac1{2q-2}\right)I-\frac{q}{2q-2}R_j.
\]
Thus at each site a bounded product has the form $(1+O(1/q))I+O(1)R_j$. Expanding gives the coefficient bound, and \eqref{eq:sign} gives the last inequality in \eqref{eq:coeff}. We will also use the same coefficient bound for a bounded number of convolutions of these absolute values. This follows by comparison with the coefficients of powers of $\prod_j(I+CR_j)$.

\begin{lemma}\label{lem:four}
For Hermitian $Z$ with $\norm{Z}_{\D}\le1$, put $\eta=\max_J\norm{K_J Z}_{\op}$, where $\norm{\cdot}_{\op}$ denotes the operator norm. Then
\[
\E_i\left[\tau(L_i(Z)^4)\right]\le e^{O(\alpha)}\sqrt{\eta}.
\]
\end{lemma}

\begin{proof}
First we bound the diagonal entries of $KZ$ in any orthonormal basis. In decreasing order of absolute value, the $l$-th entry has absolute value at most
\begin{equation}\label{eq:diagonal}
e^{O(\alpha)}l^{-7/16}.
\end{equation}
In fact this holds whenever $\norm{Z}_{\mathrm F}\le e^{O(\alpha)}$. Let $P$ be diagonal in this basis with the signs of the first $l$ entries in this ordering and zeros elsewhere. By repeated Cauchy--Schwarz and \eqref{eq:coeff},
\[
\norm{KP}_{\mathrm F}^2=\ip{P}{K^2P}\le l^{7/8}\ip{P}{K^{16}P}^{1/8}\le e^{O(\alpha)}l^{9/8}.
\]
For the last inequality expand $P$ into $l$ signed projections of rank one and apply \eqref{eq:coeff} to the $l^2$ terms. The sum of the first $l$ absolute values is $\ip{KP}{Z}\le e^{O(\alpha)}l^{9/16}$, proving \eqref{eq:diagonal}.

Expand $\tr(L_i(Z)^4)$. At each site we choose which of the four factors to conjugate by the corresponding translation. Complementary subsets give the same trace, since conjugating all four factors preserves the trace. This cancels the divisor $s=2^t$ in $\tau$. The eight remaining choices are the empty set, the four singletons and the three partitions into two pairs.

To sum these choices, independently assign to each site one of the seven nonempty choices uniformly at random. At each site sum the term doing nothing with weight one and the assigned term with weight seven. Averaging over the assignments counts each choice once. In particular, if $J$ is the set of sites assigned to a given singleton, summing there and averaging the symbols of $i$ acts on that factor by $K_J$.

Fix the assignment and first sum the singletons at positions $1$ and $3$. Write the resulting trace as $\tr(PDQE)$, so $P,Q$ are translates of $K_{J_1}Z,K_{J_3}Z$ and $D,E$ are translates of $Z$. For Hermitian matrices we have
\[
2|\tr(PDQE)|\le\tr(P|D|P|E|)+\tr(Q|D|Q|E|).
\]
To see this, expand $D$ and $E$ in orthonormal eigenbases and apply $2|ab|\le |a|^2+|b|^2$ to the two matrix entries between each pair of eigenvectors.

Consider the first term. The second follows by interchanging positions $1$ and $3$. At each remaining site choose the representative that leaves position $1$ fixed. Then $P=K_{J_1}Z$. Every remaining choice acts on position $2$ or position $4$ or both, since otherwise it would be empty or the singleton at position $3$.

Sum first over the sites $J$ whose choice acts on position $4$ and leaves position $2$ fixed. This replaces $|E|$ by a translate of $K_J|Z|$, which is bounded above by $e^{O(\alpha)}I$ by \eqref{eq:diagonal} in an eigenbasis. We may use this bound inside the trace since $P|D|P$ is positive semidefinite. Now every remaining site acts on $2$. Summing over these sites $J'$ leaves, apart from the factor $e^{O(\alpha)}$,
\[
\tr(P^2 K_{J'}|Z|)\le e^{O(\alpha)}\sqrt\eta\sum_{l\ge1} l^{-35/32}.
\]
Indeed, in an eigenbasis of $P$ use $|x|^2\le\sqrt\eta\,|x|^{3/2}$ on its eigenvalues. Pairing the two lists of absolute diagonal entries in decreasing order can only increase the sum. By \eqref{eq:diagonal} the exponent is $(3/2+1)\cdot7/16>1$. This proves the lemma.
\end{proof}

We now construct the decomposition. The identity $\ip{u}{(K_J Z)u}=\ip{Z}{K_J(uu^*)}$ explains why a single eigenvector suffices at each step. Start with $Z=X$ and fix $\lambda=e^{-C_0\alpha}$, with $C_0$ a sufficiently large absolute constant. While $\norm{K_JZ}_{\op}>\lambda$ for some $J$, choose a unit eigenvector $u$ and a sign so that
\[
V=\pm\D^{-1}K_J(uu^*),\qquad \ip{Z}{\D V}>\lambda.
\]
By \eqref{eq:coeff} there is a uniform bound $\norm{V}_{\D}^2=\ip{uu^*}{\D^{-1}K_J^2(uu^*)}\le e^{C\alpha}$. Subtract $\lambda e^{-C\alpha}V$ from $Z$. This decreases $\norm{Z}_{\D}^2$ by at least $\lambda^2 e^{-C\alpha}$, so the process stops in $e^{O(\alpha)}$ steps.

At termination Lemma~\ref{lem:four} gives $\E_i\left[\tau(L_i(Z)^4)\right]=o(1)$. Hence $\norm{\mathcal L(Z)}_{(r)}^2=o(Ns)$ by Cauchy--Schwarz, since $r\le Ns$. It remains to prove the same bound for $Y=X-Z$. By \eqref{eq:coeff} we have
\begin{equation}\label{eq:decomp}
\norm{Y}_{\D}\le2,\qquad Y=\sum_{v\in G}C_v(B_v),\qquad \norm{B_v}_{\mathrm F}\le e^{C\alpha}(C/q)^{|v|}.
\end{equation}
Here $B_v$ is Hermitian and depends only on $\supp v$. If $P$ projects onto the span of the chosen vectors $u$, then $B_v=PB_vP$ for every $v$ and $\operatorname{rank}P\le e^{C\alpha}$.

\section{The distribution of the singular values}
\label{sec:concentration}

There are two ways in which a few singular values of $\mathcal L(Y)$ might account for a large fraction of its squared norm. Most of the norm might lie in a few blocks, or each block might have a few unusually large singular values. We use the same estimate to rule out both possibilities.

For $g\in G$ put $B_{i,g}=\sum_{v\in g+W_i}B_v$. By \eqref{eq:decomp},
\[
L_i(Y)=\sum_{g\in G} U_g B_{i,g}U_g^*.
\]
To bound the interaction between two terms indexed by $g$ and $g+z$, insert $P$ on both sides of each $B_{i,g}$. The translation between the two subspaces is then $\pm PU_zP$. Accordingly, put
\[
d_z(i)=\frac1s\sum_{g\in G}\norm{B_{i,g}}_{\mathrm F}\norm{B_{i,g+z}}_{\mathrm F}\norm{PU_zP}_{\mathrm F}^2.
\]
For fixed $v,v'$ there are $s$ choices of $g$ putting them in the two cosets if $z+v+v'\in W_i$, and none otherwise. The triangle inequality gives
\[
\E_i\left[d_z(i)\right]\le \norm{PU_zP}_{\mathrm F}^2\sum_{v,v'}\norm{B_v}_{\mathrm F}\norm{B_{v'}}_{\mathrm F} q^{-|z+v+v'|}.
\]
The sum is at most $e^{C\alpha}(C/q)^{|z|}$ by \eqref{eq:decomp} and the convolution bound following \eqref{eq:coeff}. Now apply \eqref{eq:sign} to all pairs of vectors in an orthonormal basis of the range of $P$. Since its dimension is at most $e^{O(\alpha)}$, we obtain
\begin{equation}\label{eq:weighted}
\E_i\left[\sum_z R^{|z|}d_z(i)\right]\le e^{C\alpha}\qquad\text{for some }R=R(q)\to\infty.
\end{equation}
Indeed the estimate holds with the same $C$ for each fixed $R$, once $q$ is sufficiently large in terms of $R$. We may therefore let $R$ tend to infinity sufficiently slowly.

\begin{lemma}\label{lem:across}
For $f(i)=\tau(L_i(Y)^2)$ we have $\E\left[f^2\right]\le e^{o(\alpha)}$.
\end{lemma}

\begin{proof}
We know that $\E\left[f\right]\le4$. Write $\E_j$ for the average over the $j$-th symbol alone. First observe that $f\le3\E_j\left[f\right]$. Indeed, $f(i)=\ip{Y}{L_i(Y)}$ and $L_i$ is the product over $j$ of the commuting positive semidefinite maps $I+C_{i_j}$, where $i_j$ is viewed as a word supported on site $j$. Averaging replaces this factor by $I+R_j$, and $I+C_{i_j}\preceq2I\preceq3(I+R_j)$.

Decompose $f=\sum_J f_J$ by writing the identity in each variable as $\E_j+(I-\E_j)$. In $f_J$ use $I-\E_j$ on $J$ and $\E_j$ off $J$. The terms are orthogonal, since $f_J$ depends only on $J$ and has mean zero in each of its variables. Averaging $f$ outside $J$ gives a function bounded by $4\cdot3^{|J|}$ by the preceding inequality. Applying the remaining factors gives $\norm{f_J}_\infty\le4\cdot6^{|J|}$.

On the other hand, expanding the square gives
\[
f(i)=\sum_z\frac1s\sum_g\ip{B_{i,g}}{C_z(B_{i,g+z})}.
\]
The term at $z$ has absolute value at most $d_z(i)$. It depends only on the symbols in $\supp z$. Indeed, an invertible linear change at any other site can send any nonzero symbol there to any other. It fixes $z$, permutes the cosets in the sum and leaves $B_v$ unchanged because $B_v$ depends only on the support. Thus the term at $z$ is orthogonal to $f_J$ unless $J\subseteq\supp z$. Taking $\rho=(R-1)/6$ in \eqref{eq:weighted}, we obtain
\[
\sum_J \rho^{|J|}\E\left[f_J^2\right]=\sum_J \rho^{|J|}\E\left[f_J f\right]\le4\E\left[\sum_z(1+6\rho)^{|z|}d_z(i)\right]\le4e^{C\alpha}.
\]

Write $M=\E\left[f^2\right]$ and assume $M\ge1$. With probabilities $\E\left[f_J^2\right]/M$ on the subsets $J$, Jensen's inequality bounds the average of $|J|$ by $O(\alpha)/\log\rho=o(\alpha)$. Equivalently,
\begin{equation}\label{eq:variances}
\sum_j\E\left[\left(f-\E_j\left[f\right]\right)^2\right]=\sum_J |J|\E\left[f_J^2\right]=o(\alpha)M.
\end{equation}

We give the short argument turning this into a bound on $M$. Sample $i$ with density $f^2/M$ relative to the uniform measure, and denote the new expectation by $\E_*$. Then
\[
\log\frac{M}{\E\left[f\right]^2}\le \E_*\left[\log\frac{f^2}{M}\right]\le\sum_j\E_*\left[\log\frac{f^2}{\E_j\left[f^2\right]}\right].
\]
The first inequality follows from Jensen's inequality since $\E_*\left[\sqrt M/f\right]=\E\left[f\right]/\sqrt M$ and the new measure is supported on $f>0$. For the second, factor the probability of a word into the conditional probabilities of its successive symbols. The expected logarithm of each conditional probability can only increase if we also condition on all later symbols. Indeed, if $p$ and $p'$ are the finer and coarser conditional laws, the increase averaged over the symbol is $\sum_x p(x)\log(p(x)/p'(x))\ge0$ by $\log x\le x-1$. With all other symbols given, the conditional probability of the $j$-th symbol is $f^2/(q\E_j\left[f^2\right])$.

Finally, on fixing the other symbols, write $a=\E_j\left[f\right]$ and $b=\E_j\left[f^2\right]$. If $b>0$, the same logarithm inequality gives
\[
\E_j\left[f^2\log\frac{f^2}{b}\right]\le\frac{\E_j\left[(f^2-b)^2\right]}b\le\frac{\E_j\left[(f^2-a^2)^2\right]}b\le16\E_j\left[(f-a)^2\right],
\]
since $f+a\le4a$ and $a^2\le b$. When $b=0$ the contribution is zero. Summing, dividing by $M$ and using \eqref{eq:variances} gives $\log(M/\E\left[f\right]^2)=o(\alpha)$, as required.
\end{proof}

We next work within a block. Discard the indices $i$ for which
\[
f(i)>\alpha(1+\E\left[f^2\right])\qquad\text{or}\qquad \sum_z R^{|z|}d_z(i)>e^{(C+1)\alpha}.
\]
The first set contributes at most $1/\alpha$ to $\E\left[f\right]$. The second has probability at most $e^{-\alpha}$ by \eqref{eq:weighted}, so its contribution is $o(1)$ by Lemma~\ref{lem:across} and Cauchy--Schwarz.

\begin{lemma}\label{lem:within}
In every remaining block, $\tau(L_i(Y)^4)\le e^{o(\alpha)}$.
\end{lemma}

\begin{proof}
Fix such a block and write $L=L_i(Y)$. Factor $L=ASA^*$, where $A$ has groups of columns $U_g|B_{i,g}|^{1/2}$ indexed by $g\in G$, and $S$ is block diagonal with blocks $\sgn(B_{i,g})$. We will use the fact that the Gram matrix $H=A^*A$ has little squared norm far from the diagonal, in the following sense.

Choose representatives for the cosets of $\{0,i_j\}$ separately at each site. This writes every $g$ uniquely as $g_0+w$, where $g_0$ is a representative and $w\in W_i$. Group the columns of $A$ by $w$. Then $|w+w'|\le |g+g'|$, since a site where $g$ and $g'$ agree gives the same representative and the same summand there.

For $H$, $S$ and their products, the Frobenius norm of the $(w,w')$ block depends only on $w+w'$. Indeed translating the column indices by $w_0\in W_i$ preserves $B_{i,g}$ and replaces $U_g$ by $\pm U_{w_0}U_g$. Thus the same signed permutation of the columns preserves both $H$ and $S$ under conjugation. For any such matrix $M$ let $h_M(v)$ be the block norm at displacement $v$ and set
\[
Q_u(M)=\sum_{v\in W_i}u^{|v|}h_M(v)^2,\qquad u\ge1.
\]
There are $s$ blocks at each displacement, so $Q_1(M)=\tau(M^*M)$. The squared norm of the $(g,g+z)$ subblock of $H$ is at most $\norm{B_{i,g}}_{\mathrm F}\norm{B_{i,g+z}}_{\mathrm F}\norm{PU_zP}_{\mathrm F}^2$, by inserting $P$ as before. Hence
\begin{equation}\label{eq:gram}
Q_R(H)\le\sum_z R^{|z|}d_z(i)\le e^{(C+1)\alpha}.
\end{equation}

Multiplication on either side by $S$ cannot increase $Q_u$. For products we have
\begin{equation}\label{eq:conv}
Q_u(MN)\le Q_{1+2u}(M)Q_{1+2u}(N).
\end{equation}
Indeed, block multiplication gives $h_{MN}\le h_M*h_N$, where convolution is by summation on $W_i\simeq\F_2^t$. The corresponding inequality for functions follows by induction on $t$. Split the two functions according to their last bit. Let $a,b$ and $c,d$ be the weighted $\ell^2$ norms of their two respective slices at weight $1+2u$. By the triangle inequality and induction, the squared norm of the convolution at weight $u$ is at most
\[
(ac+bd)^2+u(ad+bc)^2\le\bigl(a^2+(1+2u)b^2\bigr)\bigl(c^2+(1+2u)d^2\bigr).
\]

To see why high powers help, recall that $\tau(L^2)\le e^{o(\alpha)}$. It suffices to bound $\tau(L^{4a+2})$ by $e^{O(\alpha)}$ for every fixed positive integer $a$, with the constant in the exponent independent of $a$. Interpolation will then give the result. We use the two positive semidefinite matrices
\[
B=L^a AA^* L^a,\qquad B'=A^* L^{2a}A=H(SH)^{2a}.
\]
These have the same nonzero eigenvalues, since they are obtained by multiplying $L^a A$ and its adjoint in the two possible orders.

For fixed $a$, repeated use of \eqref{eq:conv} and \eqref{eq:gram} gives $Q_{R'}(B')\le e^{O_a(\alpha)}$ for some $R'\to\infty$. Put $M=\tau(B^2)=Q_1(B')$. If $M\ge1$, H\"older's inequality with $\lambda=\log3/\log R'=o(1)$ gives
\[
Q_3(B')\le M^{1-\lambda}Q_{R'}(B')^\lambda\le e^{o(\alpha)}M.
\]
By \eqref{eq:conv}, $\tau(B^4)=Q_1((B')^2)\le Q_3(B')^2\le e^{o(\alpha)}M^2$. Interpolating between the first and fourth moments gives
\begin{equation}\label{eq:first}
M\le \tau(B)^{2/3}\tau(B^4)^{1/3},\qquad M\le e^{o(\alpha)}\tau(B)^2.
\end{equation}

In an eigenbasis of $L$, let $\lambda_j$ be its eigenvalues and $d_j$ the diagonal entries of $AA^*$. Since $-AA^*\preceq L\preceq AA^*$, we have $d_j\ge|\lambda_j|$. The diagonal entries of $B$ are $w_j=d_j\lambda_j^{2a}$. With $\theta=1/(2a)$ we have $w_j=|\lambda_j|w_j^{1-\theta}d_j^\theta$, so H\"older gives
\[
\tau(B)^2\le\tau(L^2)\left(\frac1s\sum_j w_j^2\right)^{1-\theta}\left(\frac1s\sum_j d_j^2\right)^\theta\le e^{o(\alpha)} M^{1-\theta}\tau(H^2)^\theta.
\]
Combining with \eqref{eq:first} and taking the power $1/\theta$ gives $M\le e^{o(\alpha)}\tau(H^2)$ for $M\ge1$, since $a$ is fixed. By \eqref{eq:gram}, in either case
\[
\tau(L^{4a+2})\le \frac1s\sum_j w_j^2\le M\le e^{(C+2)\alpha}
\]
for all sufficiently large $q$. Here $C$ is the original constant in \eqref{eq:gram}. Interpolating with the second moment gives $\tau(L^4)\le \exp(((C+2)/(2a)+o(1))\alpha)$. As $a$ can be arbitrarily large, this proves the lemma.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:range} assuming Lemma~\ref{lem:sign}]
The discarded blocks contribute $o(Ns)$ to the squared Frobenius norm. In the remaining blocks the sum of the fourth powers of the singular values is at most $Ns e^{o(\alpha)}$ by Lemma~\ref{lem:within}. By Cauchy--Schwarz, any $r$ of them contribute at most
\[
\sqrt{rNs e^{o(\alpha)}}\le Ns e^{-\alpha/16+o(\alpha)}=o(Ns)
\]
to the sum of squares. This proves $\norm{\mathcal L(Y)}_{(r)}^2=o(Ns)$. Adding the estimate for $Z$ from Section~\ref{sec:remainder} proves \eqref{eq:small}, and hence \eqref{eq:spread}.
\end{proof}

\section{Choosing the signs}
\label{sec:signs}

We turn to Lemma~\ref{lem:sign}. The signs in $U_vU_w$ and $U_wU_v$ differ by $(-1)^{B(v,w)}$, where
\[
B(v,w)=F(v,w)+F(w,v).
\]
Thus $U_v$ and $U_w$ either commute or anticommute. We first use this observation to replace a question about all unit vectors by a question about the norm of a sign matrix. For a related argument see Anschuetz, Chen, Kiani and King~\cite[Appendix B]{commutation}.

Since $U_v^2=(-1)^{F(v,v)}I$, the matrices $V_v=\mathrm i^{F(v,v)}U_v$ are Hermitian and unitary. For a nonempty $D\subseteq G$ define
\[
H_D=\bigl((-1)^{B(v,w)}\bigr)_{v,w\in D},\qquad \theta(D)=\max_{\norm{x}=1}\sum_{v\in D}|\ip{x}{V_v x}|^2.
\]
For complex vectors we use the inner product linear in the second argument. We claim that
\begin{equation}\label{eq:theta}
\theta(D)=\max_{f\in\R^D,\,\norm{f}=1}\left\|\sum_{v\in D}f_v V_v\right\|_{\op}^2\le\norm{H_D}_{\op}.
\end{equation}
Indeed the equality follows by maximising $|\sum_v f_v\ip{x}{V_v x}|$ in either order. For the inequality, fix $x$ and set $w_v=\ip{x}{V_vx}V_vx$. If $V_v,V_u$ anticommute, their product is skew-Hermitian, so $\operatorname{Re}\ip{w_v}{w_u}=0$. Consequently
\[
\left(\sum_v\norm{w_v}^2\right)^2=\left|\left\langle x,\sum_v w_v\right\rangle\right|^2\le\left\|\sum_v w_v\right\|^2=\sum_{v,u}(H_D)_{vu}\operatorname{Re}\ip{w_v}{w_u}\le\norm{H_D}_{\op}\sum_v\norm{w_v}^2.
\]
This proves \eqref{eq:theta}. Splitting complex coefficients in the $V_v$ basis into real and imaginary parts, and then using duality, gives
\begin{equation}\label{eq:operator}
\left\|\sum_{v\in D}g_v U_v\right\|_{\op}^2\le2\theta(D)\sum_v|g_v|^2,\qquad \sum_{v\in D}|\ip{x}{U_vy}|^2\le2\theta(D)
\end{equation}
for unit vectors $x,y$.

We describe the sets $D$ for which we need to control $H_D$. Write $S_j=\{v\in G:|v|=j\}$. For $1\le d\le t$, partition the $t$ sites into $d$ labelled classes of sizes differing by at most one. A word choosing one site and a nonzero symbol in each class, and zero elsewhere, is a \emph{transversal}. We write a transversal as a row of $d$ letters. A column corresponds to a class, and its letter records both the site and the nonzero symbol.

\begin{lemma}\label{lem:test}
One can choose $F$ so that
\begin{equation}\label{eq:test}
\norm{H_D}_{\op}\le e^{o(\alpha)}\sqrt{|D|}
\end{equation}
simultaneously for all $S_j$ and for the following subsets of the transversals of every such partition.

One may take all rows with prescribed sites or letters in any specified columns. One may also give a list of at most $dq^4$ conditions, each prescribing the letters in one or two specified columns, and take all rows satisfying at least $r$ of these conditions on pairwise disjoint sets of columns, for any $r$.

For $S_j$ the same bound holds if we replace by zero all entries of the matrix corresponding to two words with intersecting supports.
\end{lemma}

\begin{proof}
In binary coordinates choose the matrix of $F$ strictly upper triangular with independent fair bits above the diagonal. For any of the indicated matrices $H$ and any positive integer $a$,
\begin{equation}\label{eq:trace}
\E\left[\tr(H^{2a})\right]\le 2^{O(a^2)}|D|^{a+1}.
\end{equation}
To see this, form a matrix whose columns are a cyclic sequence $v_1,\ldots,v_{2a}$ of words from $D$. In the trace expansion their contribution before taking expectation is the sign with exponent $\sum_j B(v_j,v_{j+1})$, with indices taken cyclically. For each pair of coordinate rows $x,y$, the coefficient of the corresponding random bit is
\[
\sum_{j=1}^{2a}(x_j y_{j+1}+x_{j+1}y_j).
\]
The expectation is one if all these coefficients vanish and zero otherwise. Setting specified entries to zero can only remove contributions.

The kernel of the displayed bilinear form consists of the strings of period dividing two, so has dimension two. Modulo the kernel the row space is orthogonal to itself in a space of dimension $2a-2$ with a nondegenerate form. Its dimension there is at most $a-1$. Thus the original matrix has rank at most $a+1$. Choose at most $a+1$ basis columns from $D$, their positions, and the binary combinations giving all other columns. This gives \eqref{eq:trace}.

Now take $a=\lceil t^{3/4}\rceil$. The logarithm of the number of matrices is $O(tq^4\log(tq))$, since a prescription uses $O(\log(tq))$ bits and there are at most $t^t$ partitions for each $d$. This and $\log|G|$ are $o(a^2)$ as $t\ge q^{20}$. Summing \eqref{eq:trace} after division by $|D|^a$ over the nonempty sets shows that some choice of $F$ has
\[
\sum_H\frac{\tr(H^{2a})}{|D|^a}\le e^{O(a^2)}.
\]
Each summand is nonnegative and $\norm{H}_{\op}^{2a}\le\tr(H^{2a})$. Taking $2a$-th roots proves the result since $a=o(\alpha)$.
\end{proof}

Fix such an $F$ for each $q,t$. Suppose that \eqref{eq:sign} fails along a sequence for some fixed $R$. By \eqref{eq:operator}, since $\log t=o(\alpha)$, for some fixed $\delta>0$ and some $d\ge1$,
\begin{equation}\label{eq:scale}
e^{\delta\alpha}\le(R/q)^d\theta(S_d)\le e^{o(\alpha)}(eR^2\alpha/d)^{d/2}.
\end{equation}
The upper bound follows from \eqref{eq:theta}, \eqref{eq:test} and $|S_d|=\binom td q^d$. Since $x\log(1/x)\to0$ as $x\downarrow0$, the right-hand side of \eqref{eq:scale} is too small if $d/\alpha$ tends to zero or infinity. Thus $d\asymp\alpha$ and $\theta(S_d)\ge(q/C)^d$. From here on $C$ denotes a constant which may increase from one occurrence to the next.

Choose a partition into $d$ classes of nearly equal sizes uniformly at random. A fixed support of size $d$ meets every class with probability equal to the product of the class sizes divided by $\binom td$. This is at least $(2e)^{-d}$, since each class has at least $t/(2d)$ sites. Averaging at a vector maximising $\theta(S_d)$ gives a partition whose set $\T$ of transversals satisfies $\theta(\T)\ge(q/C)^d$.

Fix a unit vector $x$ attaining $\theta(\T)$. The numbers
\[
\mu(v)=\frac{|\ip{x}{V_vx}|^2}{\theta(\T)}\qquad(v\in\T)
\]
define a probability distribution on rows. Each column has at most $Cq^2$ possible letters. For every subset $D$ of $\T$ in Lemma~\ref{lem:test}, we have $\mu(D)\le C^d q^{-d}\sqrt{|D|}$ by \eqref{eq:theta}. We will use two consequences.

First, writing $\mu_J$ for the marginal on a set $J$ of columns, we have
\begin{equation}\label{eq:marginal}
\mu_J(u)\le C^d q^{-|J|}
\end{equation}
for every string $u$, since there are at most $(Cq^2)^{d-|J|}$ completions.

Second, fix $\ell\in\{1,2\}$ and constants $0<\gamma,\lambda<1$. Given any list of at most $dq^{2\ell-\lambda}$ prescriptions of $\ell$ letters in specified columns, we have
\begin{equation}\label{eq:lists}
\Prob_{v\sim\mu}\bigl(v\text{ satisfies }\gamma d\text{ prescriptions on disjoint columns}\bigr)\le q^{-\gamma\lambda d/2+o(d)}.
\end{equation}
Indeed, for $r=\lceil\gamma d\rceil$ the event is empty if $\ell r>d$. Otherwise one can choose the $r$ prescriptions in at most $(eq^{2\ell-\lambda}/\gamma)^r$ ways and fill the remaining $d-\ell r$ columns in at most $(Cq^2)^{d-\ell r}$ ways. The bound is uniform over the lists, including those chosen using $\mu$.

\section{Products of signed translations}
\label{sec:products}

Let $p$ be the largest power of two at most $\log q$ and put $m=pd$. We will reach a contradiction by taking a $p$-th power. The reason for doing so is the factor $p^{-m/2}$ in
\[
\sqrt{|S_m|}\le (etq/m)^{m/2}\le (Cq)^m p^{-m/2}.
\]
Multiplying $p$ signed translations of weight $d$ on disjoint sites gives, up to a sign, a translation of weight $m$. The difficulty is that several products may give the same translation. For transversals on disjoint sites the sum of the words determines the letters in each column, but loses their order. We need the following counting lemma.

\begin{lemma}\label{lem:permutations}
Let $\mu$ be a distribution on rows of $d$ letters, with at most $Cq^2$ possible letters per column, satisfying \eqref{eq:marginal} and \eqref{eq:lists}. Let $J$ be any set of columns and let $\U$ be a family of at most $(qp)^{|J|}$ strings on $J$. Draw $p$ independent rows with distribution $\mu_J$. Count the ways of permuting the entries within each column so that all input and output rows belong to $\U$. If any input row is outside $\U$ the count is zero. For sufficiently large $q$ the expected count is at most $p^{2m/5}$.
\end{lemma}

We prove Lemma~\ref{lem:permutations} in Sections~\ref{sec:cuts} and~\ref{sec:information}. We count the permutations themselves, even if some entries coincide. The exponent $2/5$ is chosen strictly between $1/3$ and $1/2$. Here we need it to be less than $1/2$. The reason for $1/3$ will appear in Section~\ref{sec:cuts}.

To decide which columns to use in Lemma~\ref{lem:permutations}, for each $v$ of positive mass choose $J$ maximising
\[
(qp)^{|J|}\mu_J(v_J),
\]
breaking ties arbitrarily. The empty set gives one, so for a fixed choice of $J$ the possible strings $u=v_J$ form a family $\U$ of size at most $(qp)^{|J|}$. On the remaining columns we have a different advantage. Among the rows assigned to $J$ with $v_J=u$, the total mass of those with any $k$ further letters prescribed is at most $\mu_J(u)(qp)^{-k}$. Indeed, if there is such a row, compare $J$ with the set enlarged by those $k$ columns.

We record the multiplication estimate that uses this last property. For words $z,v\in G$ write $z\subseteq v$ if $z$ is obtained from $v$ by setting some sites to zero.

\begin{lemma}\label{lem:product}
Multiply $p$ sums of the form $\sum_v g_v U_v$, allowing different coefficients in each sum. Suppose that in each sum all words have the same weight, at most $d$, and
\[
\sum_{v\supseteq z}|g_v|^2\le(qp)^{-|z|}\qquad(z\in G).
\]
Keep only the terms in the expansion for which the $p$ supports are pairwise disjoint. After collecting equal translations, the sum of the squared absolute values of the coefficients is at most $C^m$.
\end{lemma}

\begin{proof}
Start at the right and multiply one sum at a time on the left. Suppose the product so far has coefficients $h_v$ supported on words of weight $e_0\le m$. In the new sum of squared coefficients the diagonal terms contribute at most $\sum_v|h_v|^2$, using the hypothesis with $z=0$.

Consider two distinct decompositions of the same word into a left and a right factor with disjoint supports. They are of the form
\[
(a+v,b+w),\qquad(a+w,b+v),\qquad |v|=|w|=k\ge1,
\]
where $a,b,v,w$ have mutually disjoint supports. The subwords $a,b$ stay on their respective sides, while $v,w$ are exchanged. By bilinearity the two signs have ratio
\[
(-1)^{F(a,v+w)+F(v+w,b)+B(v,w)}.
\]
Thus for fixed $a,b$ and $k$ the cross terms give the quadratic form of $H_{S_k}$ with intersecting supports set to zero, applied to the vector
\[
x_v=(-1)^{F(a,v)+F(v,b)}g_{a+v}\overline{h_{b+v}}.
\]
Set $x_v=0$ if $v$ meets the support of $a$ or $b$.

Summing $\norm{x}^2$ over $a,b$ gives at most $(qp)^{-k}\binom{e_0}{k}\sum_z|h_z|^2$. Indeed, first fix $v$ and sum $|g_{a+v}|^2$ over $a$, then count the subwords $v$ of each word in the previous product. By Lemma~\ref{lem:test} the matrix norm is at most $C^d q^k$, since $\binom tk q^{-k}\le(1+1/q)^t\le e^\alpha$ and $d\asymp\alpha$. Summing over $k$ shows that one multiplication increases the squared coefficient norm by a factor at most $C^d(1+1/p)^m\le(Ce)^d$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sign} assuming Lemma~\ref{lem:permutations}]
Return to the maximising vector $x$ from Section~\ref{sec:signs}. By \eqref{eq:theta} the Hermitian matrix
\[
\sum_{v\in\T} f_v V_v,\qquad f_v=\frac{\ip{x}{V_v x}}{\sqrt{\theta(\T)}},
\]
has norm $\sqrt{\theta(\T)}$, since evaluating at $x$ attains the upper bound. Also $|f_v|^2=\mu(v)$. Split the sum according to the choice of $J$ above and let $T$ be a part of largest operator norm. Since there are at most $2^d$ parts and $T$ is Hermitian,
\[
\norm{T^p}_{\op}^2=\norm{T}_{\op}^{2p}\ge4^{-m}\theta(\T)^p\ge(q/C)^m.
\]

In a term of $T^p$ the $p$ rows form an array of $m$ letters. Call a position repeated if its site occurs more than once in the array, even with a different symbol. Write $T_k$ for the sum of terms with exactly $k$ repeated positions. By the triangle inequality, for some $k$ we have
\begin{equation}\label{eq:largepart}
\norm{T_k}_{\op}\ge(q/C)^{m/2},
\end{equation}
absorbing the $m+1$ choices into $C^m$. We will show first that this forces $k\log q=O(m)$.

Fix the pattern of equal sites in each column. Assign distinct sites to the classes of size at least two and forbid these sites everywhere else. There remain $n=m-k$ positions whose sites must be distinct. We can enforce distinctness while keeping a product of row sums. Colour the sites independently and uniformly with $n$ colours, and give each colour an independent uniform sign. Multiply each row coefficient by the colour signs at its unprescribed positions. Then multiply the whole expression by the product of all $n$ signs. Averaging over the signs gives zero unless every colour occurs exactly once. Averaging over the colours then gives $n!/n^n$ for distinct sites and zero otherwise. Thus imposing distinctness costs a factor at most $n^n/n!\le e^n$. For $n=0$ there is nothing to impose.

If row $i$ has $k_i$ prescribed sites, there are at most $C^d q^{2d-k_i}$ completions, since a prescribed site leaves only $q$ choices for its symbol. Let $c_i$ be the $\ell^2$ norm of the coefficients in this row with only its own site prescriptions imposed. By \eqref{eq:operator} and Lemma~\ref{lem:test}, the row sum has norm at most
\[
C^d q^{d/2-k_i/4}c_i.
\]
As a function of the prescribed sites in its row, $c_i$ has sum of squares at most one. The sum of $\prod_i c_i$ over all assignments of the sites to the repeated classes is also at most one. To see this, drop the distinctness requirement on these classes and sum out one site variable at a time. Each occurs in at least two different rows. Apply H\"older with exponent the number of such rows and bound each resulting norm by the counting $\ell^2$ norm. After all variables have been summed out the bound is the product of the original $\ell^2$ norms.

Since $\sum_i k_i=k$, a fixed pattern contributes at most $C^m q^{m/2-k/4}$. There are at most $\binom mk p^k$ patterns, by marking the repeated positions and giving each a representative in its column. Thus, using $p\le q^{1/20}$ for large $q$,
\[
\norm{T_k}_{\op}\le C^m q^{m/2-k/5}.
\]
Comparison with \eqref{eq:largepart} gives $k\log q=O(m)$.

We may now specify the repeated positions and their full letters in at most $2^m(Cq^2)^k=e^{O(m)}$ ways. For some specification the corresponding sum still has norm at least $(q/C)^{m/2}$. All unspecified sites are distinct and avoid the specified sites. Factor the fixed translations out on the left. This preserves the operator norm and leaves a sum of translations of weight $m-k$.

Fix also the strings $u_1,\ldots,u_p$ in the columns $J$, and move their remaining translations to the left. The sign introduced by these operations is a product of signs, one for each row. Indeed, splitting a word into its fixed and free letters introduces a sign depending only on that row, and in each interchange at least one translation is fixed. The columns outside $J$ use disjoint classes of sites from those in $J$.

For row $i$ divide the remaining coefficients by $\sqrt{\mu_J(u_i)}$. By the maximality of $J$ they satisfy the hypothesis of Lemma~\ref{lem:product}, since each site determines its column and prescribing a further subword fixes that many letters. Deleting terms or changing their phases preserves the hypothesis. Thus for this array on $J$ the coefficient vector has norm at most
\[
C^m\prod_{i=1}^p\sqrt{\mu_J(u_i)}.
\]
Multiplication by the fixed translation on the left only permutes the coefficients and changes signs.

Two arrays on $J$ can contribute to the same coefficient only if one is obtained from the other by permuting letters within each column, fixing the specified positions. Indeed every unspecified site occurs just once, so its symbol can be read from the resulting translation. Expanding the squared coefficient norm and applying Cauchy--Schwarz to each pair of vectors bounds it by
\[
C^{2m}\sum_{\mathbf u\to\mathbf u'}\prod_{i=1}^p\sqrt{\mu_J(u_i)\mu_J(u'_i)},
\]
where the sum runs over such rearrangements with all rows in $\U$. Apply $2ab\le a^2+b^2$ and pair each rearrangement with its inverse. The sum without $C^{2m}$ is at most the expected count in Lemma~\ref{lem:permutations}, hence at most $p^{2m/5}$.

Finally $m=o(t)$, so $|S_{m-k}|\le |S_m|$. By \eqref{eq:operator}, \eqref{eq:theta} and Lemma~\ref{lem:test}, the squared operator norm for the chosen specification is at most
\[
C^{2m}p^{2m/5}e^{o(\alpha)}\sqrt{|S_m|}\le(Cq)^m p^{-m/10}.
\]
This contradicts the lower bound $(q/C)^m$ as $p\to\infty$.
\end{proof}

\section{Permutations and subsets of columns}
\label{sec:cuts}

We begin the proof of Lemma~\ref{lem:permutations}. For a row $x$ of positive $\mu_J$-probability and $A\subseteq J$, write
\[
h_x(A)=-\log_q\mu_A(x_A).
\]
This is the information obtained by reading $x$ on $A$, measured in base $q$. By \eqref{eq:marginal},
\begin{equation}\label{eq:lowerinfo}
h_x(A)\ge |A|-o(d)
\end{equation}
uniformly in $x$ and $A$. We will show that if too many permutations are possible, many rows contain linearly many disjoint singletons or pairs of columns for which the reverse bound holds on every union. Section~\ref{sec:information} shows that this contradicts \eqref{eq:lists}.

\begin{lemma}\label{lem:groups}
Suppose Lemma~\ref{lem:permutations} fails along a sequence. After passing to a subsequence there is a set $V$ of rows of $\mu_J$-probability $q^{-o(d)}$, a constant $c_0>0$ and a size $\ell\in\{1,2\}$ with the following property. For every $x\in V$ there are $\lfloor c_0d\rfloor$ disjoint groups of $\ell$ columns in $J$, which may depend on $x$, such that
\begin{equation}\label{eq:unions}
h_x(A)\le |A|+o(d)
\end{equation}
for every union $A$ of these groups. In addition, for all $A,B\subseteq J$,
\begin{equation}\label{eq:extra}
h_x(A\cup B)\le h_x(A)+3|B\setminus A|+o(d).
\end{equation}
The errors are uniform over $V$ and all the indicated sets.
\end{lemma}

\begin{proof}
Call a rearrangement valid if all input and output rows belong to $\U$. As the count is at most $p^m$, failure of the lemma implies that with probability at least $\tfrac12p^{-m}=q^{-o(m)}$ there are at least $\tfrac12 p^{2m/5}$ valid rearrangements.

Fix a rearrangement and a set $D$ of destination rows. Let $A_i$ be the columns in input row $i$ whose letters go to $D$. By independence, the probability of any particular assignment of the letters sent there is
\[
q^{-\sum_{i=1}^p h_{x_i}(A_i)}.
\]
In a valid rearrangement these letters form $|D|$ rows of $\U$, so there are at most $(qp)^{|J||D|}$ such assignments. The probability of validity together with $\sum_i h_{x_i}(A_i)>|J||D|+\delta m$ is therefore at most $q^{-\delta m+o(m)}$.

There are at most $p^m2^p=q^{o(m)}$ choices of the rearrangement and $D$. Choose $\delta$ tending to zero slowly enough that the sum of these exceptional probabilities is $o(p^{-m})$. Applying the bound to both $D$ and its complement, we find that with probability $q^{-o(m)}$ we still have at least $\tfrac12p^{2m/5}$ valid rearrangements, and for every valid rearrangement and every $D$,
\[
\sum_{i=1}^p e_{x_i}(A_i)\le o(m),\qquad e_x(A)=h_x(A)+h_x(J\setminus A)-|J|.
\]
The quantity $e_x(A)$ measures how much information we obtain in excess of $|J|$ if we read the two sides separately. It is at least $-o(d)$ by \eqref{eq:lowerinfo}. Thus in every such table of subsets $(A_1,\ldots,A_p)$ all but $o(p)$ rows have $e_{x_i}(A_i)\le o(d)$, with a common error bound. For instance, if the bounds on the sum and on the negative part are $\varepsilon m$ and $\varepsilon d$ respectively, at most $2\sqrt\varepsilon\,p$ rows have excess greater than $\sqrt\varepsilon\,d$.

Number the destination rows from $0$ to $p-1$ in binary. Each bit gives one choice of $D$, namely the rows with that bit equal to one. The $\log_2 p$ tables together determine all the permutations, since they specify the destination of every entry. On each of the arrays just obtained, some bit must therefore give at least
\[
\left(\tfrac12p^{2m/5}\right)^{1/\log_2 p}=2^{(2/5-o(1))m}
\]
different tables as the rearrangement varies.

Fix $1/3<\beta<2/5$. Suppose $j$ input rows have at least $2^{\beta d}$ choices of $A$ with the preceding small excess. Even allowing arbitrary subsets for these $j$ rows and the $o(p)$ exceptions in each table, there are at most $2^p2^{(j+o(p))d}2^{\beta dp}$ tables. Hence $j\ge(2/5-\beta-o(1))p$. If the probability of a row with that many choices is $v$, the probability of seeing a positive fraction of such rows is at most $2^p v^{\Omega(p)}$ by independence. It follows that $v=q^{-o(d)}$.

We next restrict to a set $V$ of these rows, still of probability $q^{-o(d)}$, on which \eqref{eq:extra} and
\begin{equation}\label{eq:submodular}
h_x(A\cup B)+h_x(A\cap B)\le h_x(A)+h_x(B)+o(d)
\end{equation}
hold simultaneously for all $A,B\subseteq J$. For \eqref{eq:extra}, there are at most $q^{3|B\setminus A|}$ extensions from $A$ to $A\cup B$, as $Cq^2\le q^3$. The conditional probability of seeing an extension of probability less than $q^{-3|B\setminus A|-\delta d}$ is at most $q^{-\delta d}$. For \eqref{eq:submodular} use
\[
\E_{X\sim\mu_J}\left[\frac{\mu_A(X_A)\mu_B(X_B)}{\mu_{A\cup B}(X_{A\cup B})\mu_{A\cap B}(X_{A\cap B})}\right]\le1.
\]
Indeed, after cancelling the probability on the union, sum over the two differences separately for each fixed value on the intersection. By Markov's inequality and a union bound the two estimates with error $\delta d$ cost at most $2\cdot4^d q^{-\delta d}$ in probability. We may again let $\delta$ decrease sufficiently slowly.

Fix $x\in V$ and suppress its subscript. Applying \eqref{eq:submodular} also to the complements gives
\[
e(A\cup B)+e(A\cap B)\le e(A)+e(B)+o(d).
\]
Since $e\ge-o(d)$ and $e(A)=e(J\setminus A)$, any fixed number of unions, intersections and complements of sets of excess $o(d)$ again gives a set of excess $o(d)$. Also, by \eqref{eq:extra} and monotonicity of $h$, changing membership at $k$ columns increases $e$ by at most $6k+o(d)$.

Choose $Y$ uniformly from $\lceil2^{\beta d}\rceil$ of our subsets of excess $o(d)$. Join two columns by an edge if their membership in $Y$ differs with probability at most $\eta$, for a small constant $\eta>0$. Let $L$ consist of the columns in components of size one or two. We show that $Y\cap L$ takes exponentially many values.

Fix a spanning forest of the graph. By averaging, at least half of the subsets have at most $2\eta d$ forest edges whose endpoints disagree. Outside $L$ there are at most $d/3$ components. A bit at one root in each component and the list of disagreeing edges determine the subset there. This gives at most
\[
2^{d/3}\sum_{j\le2\eta d}\binom dj\le 2^{(1/3+O(\eta\log(1/\eta)))d}
\]
possibilities. Since $\beta>1/3$, taking $\eta$ small leaves $2^{\Omega(d)}$ different restrictions to $L$.

It follows that on some $S\subseteq L$ of size $\gg d$ all membership patterns occur. For completeness, the counting lemma of Sauer~\cite{sauer} says that a family of subsets of an $n$-element set realising no full set of patterns on any $k$ elements has size at most $\sum_{i<k}\binom ni$. Split according to the last element and project both families onto the first $n-1$ elements. Their union has no full set of patterns on $k$ elements, and their intersection has none on $k-1$ elements. Induction gives the bound. Apply it with $k$ a sufficiently small multiple of $d$.

Retain one member of $S$ per represented component, losing at most half of $S$. Write membership as $+1$ and nonmembership as $-1$. For each sign vector $\sigma$ on $S$ choose an extension $\Phi(\sigma)$ to $J$ of excess $o(d)$. We may arrange $\Phi(-\sigma)=-\Phi(\sigma)$ by taking complements.

The extensions can still assign arbitrary signs outside $S$. We now remove their effect except possibly at the partner of each chosen column. Intersect $k$ independent copies of $Y$, each complemented independently with probability $1/2$, to obtain $A$. Every column belongs to $A$ with probability $2^{-k}$. Conditioning on $r\in A$ simply specifies which side of each of the $k$ subsets to take. A column in another component agrees with $r$ each time with probability at most $1-\eta$, so its conditional probability of belonging to $A$ is at most $(1-\eta)^k$. Fix $k$ large enough that this is at most $1/16$.

Fix a desired subset $D\subseteq S$. Choose $\sigma$ uniformly and obtain $\sigma'$ by independently resampling every bit outside $D\cap A$. At column $r$ consider
\[
Z_r=2^k\ind_{\{r\in A\}}\Phi_r(\sigma)\Phi_r(\sigma').
\]
To compute its expectation write $\Phi_r(\sigma)=\sum_{T\subseteq S}a_T\prod_{s\in T}\sigma_s$. The sign products are an orthonormal basis by independence and counting, so $\sum_T a_T^2=1$ and $a_\varnothing=0$ by oddness. Conditional on $A$, only equal products involving shared bits survive the average. Hence
\[
\E\left[Z_r\right]=\sum_{T\subseteq D}a_T^2\Prob(T\subseteq A\mid r\in A).
\]
The terms involving a column in another component contribute at most $1/16$ altogether. If the component of $r$ has representative $s\in S$, the only other possible term is
\[
w_r=a_{\{s\}}^2\Prob(s\in A\mid r\in A).
\]
It occurs exactly when $s\in D$. In particular $w_s=1$ because $\Phi_s(\sigma)=\sigma_s$. These weights are independent of the choice of $D$.

If at least half the representatives have a partner of weight at least $1/2$, keep those pairs and use threshold $1/4$. Otherwise keep the remaining representatives as singletons and use threshold $3/4$. In either case, for any subset $D$ of the retained representatives, the means $\E\left[Z_r\right]$ on the groups selected by $D$ lie above the threshold and all other means lie below it. The gap is at least $3/16$ on either side, since an omitted partner in the singleton case has mean at most $1/2+1/16$.

Take the average of a fixed number of independent copies of $Z$ and select the columns above threshold. For any fixed number of copies this set is obtained by a fixed Boolean combination of sets of excess $o(d)$, so it also has excess $o(d)$. Since $|Z_r|\le2^k$, Chebyshev's inequality makes the expected fraction of mistakes less than any prescribed $\varepsilon>0$ by taking sufficiently many copies, independently of $d,x,D$. Some outcome therefore differs from the desired union in at most $\varepsilon d$ columns. Its correction gives excess at most $6\varepsilon d+o(d)$. Letting $\varepsilon$ tend to zero shows that every union has excess $o(d)$ uniformly. Now \eqref{eq:lowerinfo} on the complement gives \eqref{eq:unions}.

We have obtained $\gg d$ disjoint groups for each row. Keep the size accounting for at least half the probability of $V$, and discard surplus groups to leave exactly $\lfloor c_0d\rfloor$ for a sufficiently small fixed $c_0>0$. Passing to a subsequence fixes the group size.
\end{proof}

\section{Revealing a random set of columns}
\label{sec:information}

We finish by showing that the groups in Lemma~\ref{lem:groups} cannot exist. Roughly, \eqref{eq:unions} allows only one unit of information per column in a union of groups. We will use \eqref{eq:lists} to show that revealing another group usually gives at least $3/2$ units per column. The point requiring care is that the groups depend on the row. Simply naming the next group could already disclose something about its letters.

\begin{proof}[Proof of Lemma~\ref{lem:permutations}]
Suppose otherwise and take $V$ as in Lemma~\ref{lem:groups}. Draw $X$ from $\mu_J$ conditioned on $V$. For each $x\in V$ fix one collection $\mathcal G(x)$ of $a=\lfloor c_0d\rfloor$ groups of size $\ell$ as in that lemma. Fix a sufficiently small constant $\delta>0$ in terms of $c_0$.

First include each column of $J$ independently with probability $\delta^2$. Then, independently for each group of $\mathcal G(X)$, add all its columns with probability $u$, where $0\le u\le\delta$. Call the resulting set $B$. The initial sample ensures that every $B$ is possible for every row. Independently, take a uniformly random ordering of $J$ and let $T$ be its initial segment of length chosen uniformly from $0$ to $\lfloor\delta^2d\rfloor-1$. We will use this extra sample to control dependence between pairs of letters.

Write $R=B\cup T$. We measure the information in the revealed letters after the sets $B,T$ are known. At parameter $u$ this has expectation
\[
H(u)=\E_u\left[C_u(X,B,T)\right],\qquad C_u(x,B,T)=-\log_q\Prob_u(X_R=x_R\mid B,T).
\]
For any two probability laws $P,Q$ on a finite set,
\[
D(P\Vert Q)=\sum_y P(y)\log_q\frac{P(y)}{Q(y)}\ge0
\]
by $\log z\le z-1$. Thus using the true conditional law minimises the expected negative logarithm. In particular $H(u)\le \E_u\left[h_X(R)\right]$, by comparison with the marginal of $\mu_J$ on $R$. The union of the groups added has expected size $u\ell a$, and the two extra samples have expected total size at most $2\delta^2d$. By \eqref{eq:unions} and \eqref{eq:extra},
\begin{equation}\label{eq:upperH}
H(u)\le u\ell a+6\delta^2d+o(d).
\end{equation}
Since $H(0)\ge0$, the mean value theorem and \eqref{eq:upperH} give a point $0<u<\delta$ with
\[
H'(u)=\frac{H(\delta)-H(0)}{\delta}\le \ell a+6\delta d+o(d)\le\frac{11}{10}\ell a,
\]
where the last inequality holds for small enough $\delta$ and large $q$, since $a=\lfloor c_0d\rfloor$. Fix this $u$.

We compute the derivative by adding one group. The derivative of $C_u$ itself has expectation zero. Indeed, for fixed $B,T$, write $p_y=\Prob_u(X_R=y\mid B,T)$. The conditional expectation of the derivative is
\[
-\frac1{\log q}\sum_{y:p_y>0}p_y\frac{p'_y}{p_y}=0.
\]
The support is fixed thanks to the initial sample. Thus we need only differentiate the probabilities used to draw $B$. For independent choices with common probability $u$, the derivative of the expectation of a fixed function is the sum over choices of the differences obtained by forcing that choice first on and then off. This follows by differentiating the finite sum one factor at a time. Adding a group already selected makes no change. In the ordinary expectation, the difference for that group therefore appears with the probability $1-u$ that it was left out. We obtain
\begin{equation}\label{eq:derivative}
(1-u)H'(u)=\E_u\left[\sum_{G\in\mathcal G(X)}\bigl(C_u(X,B\cup G,T)-C_u(X,B,T)\bigr)\right].
\end{equation}

For any candidate row $x\in V$ the probability of $B$ given $X=x$ factors over its groups and the individual columns left over. Each local outcome has probability at least $(1-u)\delta^4$, by using just the initial sample there. Adding at most two columns to $B$ changes at most two factors for every $x$, regardless of its groups. By Bayes' rule, replacing $B$ by $B\cup G$ thus changes each conditional probability of a row by at most a bounded factor depending only on $\delta$. The same holds for any event about its letters.

Let $\nu$ be the conditional law of $X$ given $B,T,X_R$. Keeping $B,T$ fixed, the probability of an assignment on $R\cup G$ is the probability of its restriction to $R$ times the conditional probability of its letters on $G$. Thus reading $G$ increases the negative logarithm by exactly $-\log_q\nu_G(X_G)$. The preceding comparison gives
\begin{equation}\label{eq:change}
C_u(X,B\cup G,T)-C_u(X,B,T)\ge-\log_q\nu_G(X_G)-O_\delta(1/\log q).
\end{equation}

We claim that with probability $1-o(1)$, at least $9a/10$ of the groups $G\in\mathcal G(X)$ satisfy
\begin{equation}\label{eq:surprise}
-\log_q\nu_G(X_G)\ge \frac32\ell.
\end{equation}
For singletons, each column has few letters of large conditional probability. For pairs, listing the likely pairs of letters separately for every pair of columns would give a list quadratic in $d$. This is where we use the random initial segment $T$.

For the unrevealed columns let $\nu_i,\nu_{ij}$ be the one- and two-column marginals of $\nu$. Put
\[
L=\sum_{i<j,\,i,j\notin R}D(\nu_{ij}\Vert\nu_i\otimes\nu_j).
\]
We show that $\E_u\left[L\right]=O_\delta(d)$. Fix $B$ and reveal the letters of $X_B$, then read the columns in the independent random order. At each stage consider the sum of the entropies $\sum_y-\nu_i(y)\log_q\nu_i(y)$ over the remaining unrevealed columns $i$, using the conditional law at that stage. Initially this sum is at most $3d$, by comparison with the uniform law on the at most $q^3$ letters per column. It remains nonnegative.

Revealing $X_i$ decreases the entropy of a different column $j$ in expectation by
\[
\E_\nu\left[\log_q\frac{\nu(X_j\mid X_i)}{\nu_j(X_j)}\right]=D(\nu_{ij}\Vert\nu_i\otimes\nu_j).
\]
A column already in $B$ has no effect. Thus the next step gives a conditional expected decrease of at least $2L/d$, where $L$ is computed before that step. Summing over $\lfloor\delta^2d\rfloor$ steps and averaging over the random length of $T$ proves the assertion. In particular $L\le dq^{1/4}$ with probability $1-o(1)$.

Make a list of the letters in columns outside $R$ whose $\nu_i$-probability exceeds $q^{-7/4}$. There are at most $dq^{7/4}$ of them. Make a second list of pairs of letters outside $R$ with neither letter on the first list and with joint probability $p>q^{-3}$. Their product probability $p'$ is at most $q^{-7/2}$. Each such pair contributes at least
\[
p\log_q(p/p')-\frac{p-p'}{\log q}\ge p/4
\]
to $L$ for large $q$. Indeed $p/p'\ge q^{1/2}$. In writing $L$ this way we have used $z\log z\ge z-1$ to make each summand nonnegative. The subtracted terms sum to zero for each pair of columns, since both the joint law and the product law have total mass one. On the event $L\le dq^{1/4}$, the second list therefore has at most $4dq^{13/4}\le dq^{15/4}$ entries.

The lists were chosen using the revealed letters, so we must count how many lists are possible. With probability $1-o(1)$ we have $|R|\le4\delta d$. Indeed, conditional on $X$, the number of columns in the initial sample plus $\ell$ times the number of groups added is a sum of independent variables bounded by two. Its mean is at most $(\delta+\delta^2)d$ and its variance is $O(d)$. Apply Chebyshev's inequality and use $|T|\le\delta^2d$. On this event the data $B,T,X_R$ determining the lists have at most $4^d q^{12\delta d}$ possible values.

Apply \eqref{eq:lists} with $\lambda=1/4$ and $\gamma=200\delta$. Under $\mu_J$ the chance of satisfying $\gamma d$ disjoint prescriptions on either fixed list of the indicated sizes is at most $2q^{-25\delta d+o(d)}$. Take the union bound over all the possible data and divide by $\mu_J(V)=q^{-o(d)}$ to condition on $V$. Thus with probability $1-o(1)$ neither list contains $\gamma d$ disjoint prescriptions satisfied by $X$.

At most $|R|$ groups meet $R$. Of the others, fewer than $\gamma d$ can contain a listed letter and fewer than $\gamma d$ can give a listed pair, by disjointness of the groups. For each remaining singleton the conditional probability is at most $q^{-7/4}$, and for each remaining pair it is at most $q^{-3}$. Both give \eqref{eq:surprise}. Since $(4\delta+2\gamma)d<a/10$ for small enough $\delta$, this proves the claim.

Finally $-\log_q\nu_G(X_G)$ is always nonnegative. By \eqref{eq:derivative} and \eqref{eq:change},
\[
(1-u)H'(u)\ge\left(\frac9{10}\cdot\frac32-o(1)\right)\ell a,
\]
contradicting $H'(u)\le\tfrac{11}{10}\ell a$. This proves Lemma~\ref{lem:permutations} and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\end{document}